\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Rainbow Spanning Trees from Hamilton Paths of Bounded Edge Multiplicity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Rainbow spanning trees from Hamilton paths]{Rainbow Spanning Trees from Hamilton Paths of Bounded Edge Multiplicity}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
Let \(n\) Hamilton paths be given on a common set of \(n+1\) vertices.
If no pair of vertices is consecutive in more than a fixed number of paths,
then for all sufficiently large \(n\) their edge occurrences can be
partitioned into \(n\) spanning trees, each taking one edge from each path.
Under the same multiplicity restriction, the conclusion extends to
trees of bounded degree subject to an upper bound on the maximum degree of their union with multiplicities.
In both cases the number of ordered solutions is at least
\(\exp(n^2\log n-O(n^2\log\log n))\). We separate nearly tight
vertex sets and build short paths that allow individual edge choices
to be changed after most of the trees have been built.
\end{abstract}
\maketitle

\section{Introduction}

Write each of \(n\) Hamilton paths on the same vertex set of size \(n+1\)
as a row of \(n\) edges. Can we permute the entries of each row so that
each column is a spanning tree? Asthana and Goyal~\cite[Section~5]{AG}
asked this question in their study of the graphic case of Rota's basis
conjecture. Requiring each output to be a path as well fails already
on four vertices~\cite[Section~4]{AG}.

\begin{theorem}\label{th:path}
For every fixed \(K\), the answer is affirmative for all sufficiently
large \(n\) if each unordered pair of vertices occurs as an edge in
at most \(K\) input paths.
\end{theorem}

We prove the following more general result. Give the edges of the
\(i\)th tree colour \(i\). An edge common to several trees contributes
one separate edge of each corresponding colour. Let \(E\) be this
multiset of edges, with degrees and edge counts always taken with
multiplicity. A set of edges is \emph{rainbow} if the colours are distinct.

\begin{theorem}\label{th:trees}
Fix integers \(K,D\ge 2\). There are \(P,n_0\) such that the following
holds for \(n\ge n_0\). Let \(B_1,\ldots,B_n\) be spanning trees on
the same set \(V\) of \(n+1\) vertices. Suppose every tree has maximum
degree at most \(D\), every pair of vertices has edge multiplicity at most
\(K\), and
\[
 \Delta(E)\le 2n+n/(\log(n+1))^P.
\]
Then \(E\) is the disjoint union of \(n\) rainbow spanning trees.
\end{theorem}

We also count the solutions, keeping the columns ordered and the edge
occurrences distinguished.

\begin{theorem}\label{th:count}
Under the hypotheses of either theorem, the number \(N\) of valid
arrays satisfies
\[
 n^2\log n-O_{K,D}(n^2\log\log n)\le\log N\le n\log(n!).
\]
\end{theorem}

The upper bound counts all possible row permutations. Thus the
leading term in the logarithm is unchanged by requiring all columns
to be trees. Forgetting the order of the columns costs only a factor
of \(n!\).

A path has maximum degree two, so Theorem~\ref{th:path} follows
immediately. One difficulty is that a large proper vertex set can
induce a connected subpath in every input path. Counting edges then
forces every output tree to be connected on that set as well.

Maezawa and Yazawa~\cite{MY} proved the graphic conjecture for
spanning stars. Montgomery and Sauermann~\cite{MS} obtained
asymptotically tight packing and covering results for all matroids.
K\"uhn~\cite{Kuhn} proved the exact decomposition for uniform random
trees on the complete graph with high probability, and gave a
criterion for pseudorandom rooted inputs. Here the input paths may
be chosen adversarially. We use randomness to arrange their edges.

\subsection{Outline}
Two difficulties arise in trying to build the output trees one at a
time. First, a vertex set \(S\) might already contain nearly
\(n(|S|-1)\) edges. There is then little choice about the number of
edges a column must use inside \(S\). We separate such sets and
arrange the edges between them first. This leaves a family of
problems on large vertex sets with slack in all intermediate ranks.

Second, near the end there may be plenty of unused edges in total
and too little freedom within each colour. Here is the switch we use.
Suppose \(xy\) and \(uv\) have the same colour. In an early column,
put in disjoint paths from \(x\) to \(u\) and from \(y\) to \(v\),
then use \(uv\). In any tree completing these paths, \(uv\) can
be exchanged for \(xy\) if \(xy\) is still available. By chaining
switches in different columns, we can give one cell of a late column
a choice from a random list of edges. Only one edge per list is kept
out of the early columns.

The middle columns are chosen by matroid intersection. We control
their effect on the unused edges by comparing one colour at a time
with a uniform matching. A bound on the probability of any one choice will also let us count
the solutions. The last columns take a few ordinary
unused edges and one choice from each assigned list. At that point
the independent transversal theorem suffices.

\subsection{Tools and conventions}
An output column is indexed by \(c\in[n]\). The cell \((i,c)\) must
contain an edge of colour \(i\). All asymptotics are for fixed \(K,D\).
We say that an event holds with overwhelming probability if its
failure probability is \(O(n^{-A})\) for every fixed \(A>0\).
Rounding a positive power of \(n\) up to an integer will be implicit.
For an edge \(e=uv\) write
\(L_e=(\mathbf e_u-\mathbf e_v)(\mathbf e_u-\mathbf e_v)^{\mathsf T}\).
For weights \(x_e\) write \(L(x)=\sum_e x_eL_e\), and use the same
notation for an unweighted multiset. For nonnegative weights,
\(\|L(x)\|\le 2\Delta(x)\), in operator norm.

We use two standard forms of matroid intersection~\cite{Schrijver}.
In a graphic matroid of rank \(b_0\) with \(b_0\) lists of candidate
edges, one per colour, a rainbow basis exists if every flat of rank
\(b\) contains at most \(b\) entire lists (Rado's theorem). Indeed,
a failure on any subset of the colours gives such a flat by taking
the closure of their union. Also, a nonnegative vector of total mass
\(b_0\) with mass one per colour and mass at most \(b\) on every
rank-\(b\) flat is a convex combination of rainbow bases. These
statements apply after deletion and contraction, retaining parallel
edge labels.

We use the usual Chernoff and hypergeometric tail bounds and the
matrix Bernstein and Azuma inequalities~\cite[Theorems~6.1
and~7.1]{Tropp}. When we bound a sum of adapted nonnegative
variables \(Z_i\le C\) by its predictable means, we use
\[
 \mathbb E_{i-1}\exp(Z_i/C)
 \le \exp\big((\exp(1)-1)\mathbb E_{i-1} Z_i/C\big).
\]
Consequently if the sum of the conditional means is at most \(M\)
on every trajectory, the probability of exceeding \(3M+t\) is at
most \(\exp(-t/C)\). The same estimate applies to a process stopped
by setting all later increments to zero.

\section{Separating nearly tight vertex sets}\label{sec:split}

Put \(\lambda=\log(n+1)\), \(\Lambda=1000\),
\(P=20\Lambda^{10K+20}\), and \(\beta=\lambda^{-P}\).
For a nonempty set \(A\) let \(E[A]\) be the edges inside \(A\) and put
\[
 \sigma(A)=n(|A|-1)-|E[A]|.
\]
This is nonnegative since each input tree induces a forest on \(A\).

\begin{lemma}\label{lem:parts}
There is a number \(\eta\) between \(\lambda^{-P}\) and
\(\lambda^{-20}\) and a partition of \(V\) into a bounded number
of sets \(S_f\) of size \(\Omega(n)\) and a set \(R\) of
\(O(\eta^{\Lambda-12}n)\) other vertices. Write
\(\gamma=\eta^{12}\), \(\kappa=\eta/10\). Each \(S=S_f\) satisfies
\(\sigma(S)=O(\eta^{\Lambda-12}n^2)\), each of its vertices has
at most \(\gamma n\) incident edges leaving \(S\), and
\begin{align}
 |E[X]|&\le (1-\kappa)n(|X|-1)
       &&(2\le |X|\le 3|S|/4,\ X\subset S),\label{eq:in}\\
 |E[S]\setminus E[X]|&\ge (1+\kappa)n(|S|-|X|)
       &&(3|S|/4<|X|<|S|,\ X\subset S).\label{eq:out}
\end{align}
\end{lemma}

\begin{proof}
Start with \(V\). Put \(t_0=\beta\), \(t_{j+1}=t_j^{1/\Lambda}\).
After \(j\) splits, if a current part \(A\) contains a set \(B\)
with \(2\le |B|\le 3|A|/4\) and
\(\sigma(B)\le t_{j+1}n(|B|-1)\), split off \(B\).
While \(t_{j+1}<1/10\), the multiplicity bound gives
\(|B|\ge 1.8n/K\), and \(|A\setminus B|\ge |B|/3\).
Thus fewer than \(10K+10\) splits are possible, throughout which
\(t_{j+1}\le\lambda^{-20}\).
For \(C=A\setminus B\), summing the degree upper bound over \(B\)
gives
\[
 \sigma(C)=\sigma(A)-n|B|+|E[B]|+|E(B,C)|
 \le\sigma(A)+\sigma(B)+n+\beta n|B|.
\]
At termination, with \(\eta=t_{j+1}\), each remaining part has
slack \(O(\eta^\Lambda n^2)\) and satisfies \eqref{eq:in}
with \(\eta\) in place of \(\kappa\).

Fix a part \(A\). Its outgoing cut has size at most
\(\beta n|A|+2n+2\sigma(A)\). For \(W\subseteq A\) of size
\(w\le |A|/4\), the degrees on \(W\) sum to at least
\(2nw-O(\beta n^2+n)\), by subtracting the degrees off \(W\)
from \(2n^2\). Subtracting the outgoing cut and \(|E[W]|\) gives
\[
 |E[A]\setminus E[A\setminus W]|
 \ge (1+\eta)nw-O(\eta^\Lambda n^2).
\]
Minimize \((1+\eta/4)n(|X|-1)-|E[X]|\) over \(X\subseteq A\)
of size at least \(3|A|/4\), obtaining \(S\).
Comparison with \(A\) gives \(|A\setminus S|=O(\eta^{\Lambda-1}n)\)
and \(\sigma(S)=O(\eta^\Lambda n^2)\).
Comparison with any subset of \(S\) of size at least \(3|A|/4\)
gives \eqref{eq:out} with \(\eta/4\). For sets \(X\) of size between
\(3|S|/4\) and \(3|A|/4\), subtract the bound on \(|E[X]|\)
from \(n(|S|-1)-\sigma(S)\). The surplus
\(\eta n(|X|-1)-\sigma(S)\) is at least
\((\eta/5)n(|S|-|X|)\).

Finally remove the set \(H\) of vertices in \(S\) with more than
\(\gamma n/2\) outgoing edges. The cut estimate gives
\(|H|=O(\eta^{\Lambda-12}n)\). Each remaining vertex loses at most
\(K|H|\) extra neighbours counted with multiplicity. To check
\eqref{eq:out} on the smaller set, apply the preceding bound to
\(X\cup H\), and subtract at most \(K|H|\) per vertex outside
\(X\cup H\) in \(S\). The upper bound \eqref{eq:in} is inherited.
All removed vertices go into \(R\).
\end{proof}

\section{Placing the edges between parts}\label{sec:between}

Treat each vertex of \(R\) as a separate part, alongside the large
parts \(S_f\). Write \(q+1\) for the number of parts,
\(E_f=E[S_f]\), \(r_f=|S_f|-1\). Thus \(q+\sum_f r_f=n\).
For each input tree, contract the components of its forest in each
part. Root the resulting tree and visit its vertices in parent-first
order. For each part other than the root part, retain the incoming
edge of its first visited component. Call the \(q\) edges so obtained
the \emph{connecting edges} of that colour. Projecting their endpoints
to their parts gives a tree on the parts, since each new part attaches
to an earlier one.

Assign each remaining interpart edge to the part of its child
endpoint. The number assigned to \(S_f\) in colour \(i\) is
\[
 s_i^f=r_f-|B_i[S_f]| .
\]
Indeed, every component after the first has one such edge. None is
assigned to a singleton. We call these the \emph{extra edges} of \(S_f\).
They lead to a separate obligation for each colour, to be paid from
the same \(r_f\) cells as the internal edges.

\subsection{Allocating cells}
For \(q>0\), \(q=o(n)\), the least prime above \(q\) is at most
\(2q\). By Ercan's incidence theorem~\cite[Theorem~B]{Ercan},
there is a simple \(q\)-regular bipartite graph on \(n\) rows and
\(n\) columns on which any such sequence of rational rank-\(q\)
bases can be placed to give a basis in each column. Apply this to
the reduced incidence vectors of the projected trees. Thus the cells
of this graph receive the connecting edges so that on contracting
the parts each column is a tree. When \(q=0\) use the empty graph.

Split the complementary bipartite graph into regular graphs of
degrees \(r_f\) by grouping its perfect matchings. Assign one graph
to each \(S_f\). Before filling the connecting edges, randomly permute
the row labels of all these graphs together. For part \(S_f\) the set
\(C_c^f\) of colours assigned to column \(c\) is now a uniform
\(r_f\)-subset. We may fix the permutation so that for all \(f,c\)
\begin{equation}\label{eq:cal}
 \left\|\frac1{r_f}\sum_{i\in C_c^f} L(B_i[S_f])
                 -\frac1n L(E_f)\right\|=o(\eta^{20}).
\end{equation}
Indeed the summands before normalization have norm at most \(2D\).
Matrix concentration for sampling without replacement~\cite{GN}
gives error \(O(n^{-1/4})\) simultaneously with overwhelming probability.
The incidence theorem applies after the permutation by its universal
choice of graph. All connecting edges are now fixed.

\subsection{Exceptional colours}
Call a colour exceptional if any \(s_i^f>\gamma n\).
Their number \(e_*\) is \(O(\eta^{\Lambda-24}n)\) since
\(\sum_i s_i^f=\sigma(S_f)\). For an exceptional colour place, in
each part, its internal and extra edges in its assigned cells by a
uniform random perfect matching subject to the following restrictions.
Proceed one colour and part at a time, imposing restrictions separately
in each column.
\begin{itemize}
\item The child of an extra edge avoids all connecting endpoints
and all earlier exceptional endpoints.
Its parent avoids all earlier exceptional children.
\item Both ends of an internal edge avoid the connecting endpoints,
the earlier exceptional children and the earlier exceptional internal
endpoints.
\end{itemize}
Here earlier endpoints refer to previously placed edges other than
the connecting edges. In particular, exceptional internal edges form
a matching \(J_c^f\) in each part, and the exceptional extra edges
have distinct children \(Z_c^f\subseteq S_f\) disjoint from that
matching. All their parents are outside all the child sets.

For each edge, at most \(O(De_*+\gamma n)\) columns are lost.
Only the endpoint in a large part has to avoid connecting edges for
an extra edge. Every vertex in a large part has at most \(\gamma n\)
interpart occurrences. A cell forbids \(O(D(e_*+q))\) candidate edges,
since only \(O(e_*+q)\) endpoints have been used there in total.
Hall's theorem applies. In a bipartite graph of width \(t\) missing
at most \(u=o(t)\) neighbours at each vertex, the probability of a
given edge in a uniform perfect matching is at most \(1/(t-2u)\).
Indeed one can switch that edge with at least \(t-1-2u\) others,
and the resulting matching determines the inverse switch.

For \(v\in S_f\) and \(Y\subseteq S_f\), write \(d_f(v,Y)\) for the
number of edges of \(E_f\) from \(v\) to \(Y\).
We can ensure simultaneously
\begin{equation}\label{eq:Z}
 d_f(v,Z_c^f\cup V(J_c^f))\le \eta^{10}n .
\end{equation}
At a given column each matching contributes at most \(2K\) to
this count. The sum of conditional expectations is \(O(De_*)\)
by the probability bound \(O(1/n)\) per edge, the bound \(De_*\)
on exceptional occurrences at any vertex and
\(d_f(v,S_f)=O(n)\). The exponential estimate in Section~1 applies.
Each vertex belongs to such exceptional supports in \(O(De_*)\)
columns.

\subsection{The other extra edges}
Set \(\alpha=1/100\), and select \(T=\lceil n^{1-\alpha}\rceil\)
columns uniformly for later switches. We call these the early columns.
They receive no further extra edges. Divide the rest of the columns
uniformly into groups of roughly equal sizes, one active part \(S_f\)
per group. In its group reserve a disjoint batch of
\(b_0=\lceil\eta^{-14}\lambda^2\rceil\) columns for each \(z\in R\).
The remaining main group for \(S_f\) still has size \(\Omega(n)\),
since \(|R|b_0=o(n)\).

For each extra edge assigned to \(S_f\) in a nonexceptional colour,
require the child to avoid the connecting endpoints, and both ends
to avoid exceptional children and internal matching endpoints.
Before the random division there are \(\Omega(n)\) eligible cells
in its row for \(S_f\), by the same incidence bounds as above.
Hypergeometric tails therefore give \(\Omega(n)\) eligible cells
in the main group and \(\Omega(b_0)\) in any specified batch.
Each row has \(\Theta(T)\) early cells for each part, and each
vertex lies in exceptional supports in \(o(T)\) early columns,
simultaneously.

At a main column for \(S_f\), delete \(S_f\) from the tree on parts
formed by the connecting edges. Choose uniformly a component containing
another large part if one exists. There are only \(O_K(1)\) such
components. Use independent choices over columns. An extra edge whose
parent is in another large part is eligible there only when the
chosen component contains that parent. There remain \(\Omega(n)\)
eligible columns for each such edge by concentration. For an edge
with parent \(z\in R\) use its batch and always choose the component
containing \(z\).

Place these edges sequentially, uniformly among eligible vacant
cells subject also to distinct children in the column and a bound
\(a_0 n\), \(a_0=\eta^4\), on their number there. In a main group,
the three exclusions cost at most \(\gamma n,\gamma n,
O(\gamma n/a_0)\) columns respectively. In a batch they cost at most
\(D,K,O(D/a_0)\), since all the edges in question use \(z\).
Thus the conditional probabilities for an individual column are
\(O(1/n)\) and \(O(1/b_0)\) respectively. For the set \(Y_c^f\)
of children just placed we may require
\begin{equation}\label{eq:Y}
 d_f(v,Y_c^f)\le\eta^{10}n
\end{equation}
for every \(v,c,f\). Indeed the predictable sum in a main column is
\(O(\gamma n)\), and in a batch \(O(Kn/b_0)\), since at each child
there are at most \(\gamma n\) possible edges in the former case and
\(K\) in the latter. Again each increment is bounded by \(K\).

\subsection{The local task}
Suppress \(f\) and write \(S,r,E_S\) for \(S_f,r_f,E_f\).
At column \(c\) delete \(Z_c\). When there are extra edges in the active part, the component chosen above attaches
to \(S\) by one connecting edge, at a vertex \(u\). Represent the
extra edges just placed by a star \(P_c\) from \(u\) to \(Y_c\).
This star is empty in other parts and when \(Y_c\) is empty.
It is disjoint from \(J_c\), and \(u\) is distinct from its leaves.
Contract \(J_c\) and \(P_c\) on the retained vertices. The number
of unfilled cells of \(S\) at \(c\) is exactly
\[
 r_c'=r-|Z_c|-|J_c|-|Y_c|.
\]
This is the rank of the resulting complete graphic matroid. An
internal edge is allowed if it avoids \(Z_c\) and is a nonloop after
contraction. We must complete a basis in every column with these
edges. Section~\ref{sec:end} shows how to undo the contractions.

The vertex classes in the contraction consist of singletons, pairs,
and one distinguished class \(G_c\) containing the star. When the
star is empty choose a singleton for \(G_c\). Each remaining colour
has a forest of \(r-s_i^f\ge r-\gamma n\) internal edges to place
and exactly that many cells. Each edge is forbidden in
\(O(De_*+\gamma n)\) columns. Indeed a loop must use an endpoint
of \(J_c\) or a leaf of \(P_c\). Conversely, in one cell at most
\(D|Z_c|+|J_c|+|Y_c|\) edges of its colour are forbidden, by the
forest property. We will use both bounds.

\section{Rank estimates within a part}\label{sec:rank}

Work in a fixed \(S\). We can treat the parts independently, since
each cell has already been assigned to one part or to a connecting
edge. Let \(C_c\) be its original set of \(r\) colours from
\eqref{eq:cal}. Write
\[
 M_c=\frac1r\sum_{i\in C_c}L(B_i[S]).
\]
In comparing weights we use two consequences of the operator norm.
If two Laplacians differ by at most \(\varepsilon\) in norm,
the total weights crossing a partition differ by at most
\(\varepsilon w\), where \(w\) is the number of vertices outside
a largest block. Indeed the crossing weight is half the sum of the
quadratic forms on the block indicators. For the largest block one
can use its complement, since Laplacians annihilate constants.
The total weight internal to disjoint sets of total size \(v\)
changes by at most \(\varepsilon v\), by writing twice the internal
weight as the degree sum minus the cut.

\begin{lemma}\label{lem:cut}
Partition \(S\setminus Z_c\) into \(k+1\) blocks, respecting the
contractions of \(J_c,P_c\). Let \(w\) count the vertices off a
largest block. For \(1\le k\le r/2\) the edges of the colours in
\(C_c\) crossing this partition, divided in weight by \(r\), have
total weight at least
\[
 k+c_0\eta w
\]
for a fixed \(c_0>0\). This holds also after deleting \(o(\eta n)\)
colours or a set of edges of maximum degree \(o(\eta n)\), on
decreasing \(c_0\).
\end{lemma}

\begin{proof}
First add \(Z_c\) to a largest block and use \(E_S\) with weights
\(1/n\). If the enlarged block has size greater than \(3|S|/4\),
\eqref{eq:out} counts weight at least \((1+\kappa)w\) outside its
internal edges. Edges internal to the other blocks have weight at
most \(w-k\), by the forest condition. Otherwise \eqref{eq:in}
summed over the blocks gives crossing weight at least
\(k+\kappa(r-k)-\sigma(S)/n\). Here \(r-k\ge r/2\) and
\(\sigma(S)=o(\eta n^2)\). Both bounds give the claimed margin.
Use \eqref{eq:cal} to pass to \(M_c\). Deleting \(Z_c\) loses
only \(O(\eta^{10}w)\) by \eqref{eq:Z}, charged at the vertices
outside the enlarged block. Each further colour deletion costs at
most \(Dw/r\), and a deletion of maximum degree \(o(\eta n)\)
costs \(o(\eta w)\).
\end{proof}

For an early column the same two-block estimate applies to
\emph{every} cut on \(S\) before deletion and contraction, by the
proof. In particular the unweighted graph of the original colours
of \(C_c\) has at least \(c\eta n w\) crossing edges when the
smaller side has \(w\) vertices. This will let us find the paths
used for switches.

\begin{lemma}\label{lem:rank}
At a fixed column, start with the internal edges in \(C_c\), delete
\(O(a_0n+e_*)\) colours and a set of maximum degree \(o(\eta n)\),
and keep just the allowed edges. Give them weights
\((1+o(\eta))/r\), uniformly, obtaining \(x\).
Let \(U_c\) be the set of vertices in \(V(J_c)\cup G_c\).
Suppose a nonnegative vector \(y\) on the same allowed edges
has mass \(r_c'\) and satisfies
\[
 \|L(y)-L(x)\|\le c_1\eta,\qquad
 |d_y(v,U_c)-d_x(v,U_c)|\le c_1\eta\quad(v\notin G_c).
\]
Here Laplacians and weighted incidences are on \(S\setminus Z_c\)
before contraction. For a sufficiently small constant \(c_1>0\)
the vector \(y\) is in the base polytope after contraction.
\end{lemma}

\begin{proof}
Test a flat of rank \(b<r_c'\) by its partition of the contracted
classes into connected blocks, including isolated classes.
For \(b>r_c'/2\), let \(k=r_c'-b\).
Its lifted partition has \(k+1\) blocks. Lemma~\ref{lem:cut}
applies to \(x\), with a smaller constant, since loops cannot
cross and the crossing mass is \(O(w)\). The perturbation leaves
crossing weight at least \(k\), as required.

For \(b\le r_c'/2\), discard blocks with only one class, which
contain no allowed edge. The other blocks use at most \(2b\) classes.
Pick one representative per class, taking the centre of the star
for \(G_c\) when present. On representatives alone, the internal
weight under \(M_c\) is at most \((1-\kappa)b+o(\eta b)\)
by \eqref{eq:in} and \eqref{eq:cal}, since each block has size
at most \(b+1\). Deletion and the specified reweighting give the
same upper bound for \(x\). The change to \(y\) costs at most
\(2c_1\eta b\).
Any further internal edge has one endpoint in \(U_c\) and the other
in a class different from \(G_c\). There are at most \(4b\) vertices
in the latter classes under consideration. At each such vertex,
\(d_x(v,U_c)=O(\eta^{10}+K/n)\) by \eqref{eq:Z}, \eqref{eq:Y}
and the multiplicity bound at the centre. These edges contribute
at most \(4b(c_1\eta+o(\eta))\). For small enough \(c_1\) the total
is at most \(b\), including \(b=0\).
\end{proof}

\section{Reserving choices in early columns}\label{sec:reserve}

Use the parameters
\[
 m=\lceil n^\alpha\rceil,\quad
 L=\lceil n^{\alpha/3}\rceil,\quad Q=m+L,\quad
 R_0=\lceil n^{\alpha/10}\rceil,\quad
 s=\lceil \lambda^{2P+4}\rceil,\quad U=\lceil n^{2\alpha}\rceil .
\]
In particular \(s=n^{o(1)}\) and \(\eta^2s\ge\lambda^4\).
Choose \(Q\) final columns uniformly outside the early columns.
All other columns are called middle columns.
Each remaining colour \(i\) has \(h_i=\Theta(Q)\) unfilled cells
in the final columns, by hypergeometric concentration.
Also, for each of its edges, only \(O(\gamma Q)\) of those cells
are forbidden, since the original bound is \(O(\gamma n)\).
We fix such a choice. Put \(q_i=h_i-L\).

In each colour take a uniform random permutation of the internal
edges, independently between colours. Its first \(q_iR_0\) entries
give \(q_i\) disjoint ordered lists of length \(R_0\).
Each vertex belongs to \(O(mR_0)\) listed edges with overwhelming
probability, by independence between colours, the degree bound \(D\)
and the fact that each colour has \(\Theta(n)\) edges.
The following construction leaves the choice of one edge from each
list open until the end.

\begin{lemma}\label{lem:reserve}
For lists satisfying the incidence bound above we can fill all
early columns so that each list has its first edge unused and all
other edges placed. Later, independently for each list, we may
release any one of its edges in place of its first edge, keeping
all early columns complete. The union of the early edges and the
lists has maximum degree \(o(\eta^{20}n)\).
\end{lemma}

\begin{proof}
For a list \(x_0,\ldots,x_{R_0-1}\), we install one switch for
each pair \(x_{j-1},x_j\), using different early columns of its
colour. At a switch the edge initially placed is \(x_j\).
We install switches in decreasing order of \(j\) within each list.
All other edges used at this stage are outside all lists.

\medskip
\noindent\textit{Constructing switches.}
Choose a uniformly random eligible early column, with a free cell
of the prescribed colour. Require all displayed endpoints to avoid
\(Z_c,V(J_c)\) and all vertices of previously installed switches
in that column. Allow at most \(\lceil n^{3\alpha}\rceil\) switches
per column. With four distinct endpoints, connect corresponding
ends of the two edges by two vertex-disjoint rainbow paths, using
distinct colours across both paths. With one shared endpoint,
connect the other two, avoiding the shared one. These paths are
required to avoid all previously used vertices in this column,
the other displayed endpoints, and \(Z_c,V(J_c)\). Use only unused
edges of colours with cells free there, excluding the displayed
colour. Together with \(x_j\) the paths form a tree on their
vertices, and replacing \(x_j\) by \(x_{j-1}\) leaves a tree on
the same vertices. In particular no later completion can spoil
this exchange.

We justify the choices while stopping if the total path use at
one vertex or in one colour reaches \(U\). Before a stop, the
displayed colour has \(\Theta(T)\) eligible columns. Indeed its own
prior uses and the columns occupied at the displayed endpoints cost
\(O(U+mR_0)\) in addition to \(o(T)\) exceptional exclusions.
The number of full switch columns is
\(O(nmR_0/n^{3\alpha})=o(T)\).

\medskip
\noindent\textit{Short paths with bounded use.}
Set \(\ell=\lceil C\eta^{-2}\lambda\rceil\) for a sufficiently
large constant \(C\). For each early column \(c\), consider the
symmetric transition matrix \(K_c\) on \(S\) giving each edge
of the original colours \(C_c\) probability \(\theta/n\) in
each direction and allocating the remaining probability to holding.
Choose the fixed \(\theta>0\) small enough to ensure holding
probability at least \(1/2\).

For each path request remove forbidden vertices, colours and
edges, redirecting lost probabilities to holding at retained
vertices. The resulting symmetric stochastic matrix \(P_c^*\)
has lost at most
\[
 \delta=O\big(\eta^{10}+
      (n^{3\alpha}\ell+U+mR_0)/n\big)
\]
in transition probability at each retained vertex. Indeed
\eqref{eq:Z} bounds losses to exceptional vertices, and there
are \(O(e_*+n^{3\alpha}\ell)\) excluded colours and
\(O(n^{3\alpha}\ell)\) other excluded vertices, with losses
bounded by \(D\) and \(K\) edges apiece. The term \(U+mR_0\)
covers previous path edges and all lists. These estimates include
the extra exclusions for a second path. In particular
\(\delta\ell=o(1)\).

The cut estimate after Lemma~\ref{lem:cut}, charged at the smaller
retained side, gives conductance \(\Omega(\eta)\). The lazy
reversible chain has uniform stationary distribution on
\(\Theta(n)\) vertices. Cheeger's inequality~\cite{LP} and the
spectral theorem give
\((P_c^*)^t(u,v)=\Theta(1/n)\) uniformly for \(t\ge\ell/4\).
Extend \(P_c^*\) by zero outside its support. Entrywise
\(P_c^*\le K_c+\delta I\).

Sample an \(\ell\)-step walk starting at \(u\), conditioned to end
at \(v\), the prescribed path endpoints. Given the step from
one vertex to another, use the corresponding edge probabilities,
so that parallel edges are distinguished. The probability of
visiting \(x\) at time \(t\) equals
\[
 \frac{(P_c^*)^t(u,x)(P_c^*)^{\ell-t}(x,v)}
      {(P_c^*)^\ell(u,v)} .
\]
One factor in the numerator is \(O(1/n)\). Thus this probability
is bounded by a constant times the shorter transition probability,
which can in turn be bounded using the corresponding power of
\(K_c+\delta I\).

A particular colour occurs at a given step with probability
\(O(D/n)\). To see this, insert its transition matrix at that step
in the numerator. Its row and column sums are at most \(\theta D/n\),
and one adjacent stretch has length at least \(\ell/4\).
The probability that two given steps repeat a colour is also
\(O(D/n)\). Of the three stretches around those steps one has
length at least \(\ell/4\). Replace its entries by \(O(1/n)\).
If it is the middle stretch, the two remaining factors for each
colour are bounded by \(\theta D/n\) and their sums over colours
by one. If it is an end stretch, sum out the adjacent occurrence
of the colour using the row or column bound, then sum the
other occurrence over colours. Dividing by the endpoint probability
gives the assertion. Reject walks that repeat a colour among
nonholding steps. This costs \(O(D\ell^2/n)=o(1)\) in probability.
Erase loops and holds to obtain a simple path. For a second path
repeat this conditional procedure with the first path excluded.

For a fixed vertex the sum of predictable probabilities of use over
all requests before stopping is \(O(mR_0\ell)\). Indeed each column
has conditional probability \(O(1/T)\) of being selected. For each
fixed column and time, sum the preceding visit bound over all
prescribed endpoints, each used \(O(mR_0)\) times. The row and
column sums of the comparison powers are at most
\((1+\delta)^\ell=1+o(1)\). Summing over \(T\) columns cancels
the factor \(1/T\). For a fixed colour the same estimate follows
from \(O(nmR_0)\) requests and the per-step bound.
Both predictable sums are \(o(U)\). Each switch contributes at
most a constant at one vertex or colour, so the stopped exponential
bound and a union bound show that no stop occurs with overwhelming
probability.

\medskip
\noindent\textit{Completing early columns.}
For each early column, contract its installed forest in addition to
\(J_c\) after deleting \(Z_c\). Let \(r_*\) be the remaining rank,
also the number of unfilled cells. We have \(r_*=r-o(\eta n)\).
For each unfilled cell draw \(s\) independent edges with replacement
from its colour, avoiding used and listed edges, deleted vertices
and contraction loops. Each colour has at least \(r-o(\eta n)\)
choices, since previous columns cost at most \(T\) edges, the
installed forest has \(O(n^{3\alpha}\ell)\) edges in that column,
and a forest loses at most the contracted rank in loops.
The sampled edges have maximum degree \(O(s)\) with overwhelming
probability, by scalar concentration at every vertex.

Consider a flat of rank \(b\le r_*/2\). Its lifted rank is at most
\(b+o(n)\), so each draw lies in it with probability at most \(0.6\)
for large \(n\). There are at most \(n^{O(b)}\) flats, as a rank-\(b\)
flat is generated by \(b\) pairs of quotient vertices. The chance
of confining \(b+1\) specified colours is at most
\(0.6^{s(b+1)}\), paying for the flats and colour choices.
At rank zero no allowed edge is present.

For \(b>r_*/2\) put \(k=r_*-b\ge1\). A failure leaves at most
\(k-1\) colours with a sampled crossing edge. Write \(w\) for
the number of vertices outside a largest lifted block, so \(k\le w\).
For \(k\le c_2\eta n\) with \(c_2\) sufficiently small,
Lemma~\ref{lem:cut} leaves \(\Omega(\eta n w)\) crossing edges
after excluding those \(k-1\) colours, since their cost is
at most \(Dkw\). This application also deletes the occupied
colours, all lists, paths and earlier completions. Inductively
their edge loss has maximum degree \(O(mR_0+U+Ts)=o(\eta^{20}n)\).
Edges that become loops cannot cross the lifted partition.
The miss probability \(\exp(-\Omega(\eta sw))\) pays for the
\(n^{O(w)}\) choices of off-largest vertices, partition and
excluded colours. If \(k>c_2\eta n\), each of the \(b+1\)
tested colours has at least \(k-o(\eta n)\ge k/2\) crossing
edges by its original forest rank and the bound on losses.
The miss probability \(\exp(-\Omega(sk))\) pays for
\(n^{O(n)}\) tests.

Rado's theorem now completes the column. All these estimates
are conditional on the previous successful choices, so we can
complete all \(T\) columns with the stated degree bound.
To release \(x_j\), exchange \(x_0\) for \(x_1\), then \(x_1\)
for \(x_2\), and so on, placing the currently free edge and
freeing the next one. The paths of different switches in a
column are vertex-disjoint, so all these exchanges remain valid.
\end{proof}

\section{The middle columns}\label{sec:middle}

For each colour keep aside its \(q_i\) unplaced list edges.
The remaining supply equals its number of middle cells plus \(L\).
We will fill all the middle columns, leaving \(L\) edges per colour
for the final columns. Two properties of these leftovers matter.
They must have maximum degree \(O(L)\) in total, and each colour
must have few edges forbidden at any one final column.

\subsection{A matching estimate}

\begin{lemma}\label{lem:matching}
Let a bipartite graph have \(t\) vertices on each side and at most
\(\delta t\) missing neighbours at each vertex, where \(\delta<1/50\)
and \(t\) is large. In a uniform perfect matching each allowed
edge has marginal probability \((1+O(\delta+1/t))/t\).
On revealing the partner of a specified vertex, the marginal of
each edge surviving deletion of that matched pair changes by
\(O(t^{-2})\).
\end{lemma}

\begin{proof}
Hall's theorem gives a perfect matching containing any prescribed
edge. The switching bound in Section~\ref{sec:between} gives the
upper bound. For two allowed partners \(a,b\) of a fixed vertex,
a matching using \(a\) can be switched to use \(b\) unless the
partner of \(b\) is forbidden at \(a\). Conditional on using \(a\)
the residual matching is uniform, so this failure probability is
\(O(\delta+1/t)\) by the same upper bound. The switch is reversible.
This compares all partner counts and gives the first assertion.

For the second estimate we give a counting argument. Let \(d\) be
the maximum missing degree. We prove by induction on the current
size \(t\) that the change is at most \(64/g^2\), where
\(g=1+\max\{t-12d,0\}\). For \(g\le8\) this is immediate. Otherwise
put \(h=(t-1-2d)^{-1}\). By switching, any single partner has
probability at most \(h\), even after the first exposure. We have
\(dh\le1/10\), \(h\le 2/g\), and \(64/(g-1)^2\le128/g^2\).

Write \(p_a\) for the marginal of \(jy\) given \(i\mapsto a\),
where \(i\ne j\) and \(a\ne y\). Compare two feasible choices
\(a,b\ne y\), \(a\ne b\). In the first class let \(k\) be the row
matched to \(b\). If \(ka\) is allowed, interchange the partners of
\(i,k\). This gives a bijection of the switchable matchings in the
two classes, preserving the indicator \(X\) of \(jy\).

In the first class, let \(B\) be the event that the switch fails.
Then \(\Pr(B)\le dh\). In each failing fibre indexed by \(k\ne j\),
the conditional mean of \(X\) differs from \(p_a\) by at most
\(128/g^2\) by induction. On the fibre \(k=j\), \(X=0\), and
both \(p_a\) and the fibre probability are at most \(h\). Thus
\[
 |\mathbb E[(X-p_a)\mathbf{1}_B]|
 \le 128dh/g^2+h^2.
\]
Dividing by \(\Pr(B^c)\) bounds the change on restricting to
switchable matchings by \(20/g^2\). Applying this on both sides
gives \(|p_a-p_b|\le40/g^2\). Finally average over \(b\). The
exception \(b=y\) contributes at most \(h^2\), closing the induction.
For \(24d\le t\) we obtain the claimed bound with constant \(256\).
\end{proof}

\subsection{A distribution on the next column}

For each colour make a bipartite graph between its remaining edges
and its middle cells together with \(L\) extra positions accepting
any edge. The extra positions record the leftovers. Join an edge to
a middle cell exactly when it is allowed there. Initially the two
sides have common size
\[
 t_i^0=r+O(\gamma n+T+Q),
\]
and the missing degree on either side is \(O(a_0 n)\).
Process the middle columns in a uniform random order, deleting each
assigned edge and position from its colour graph. When \(m'\)
middle columns remain, put \(t=m'+L\). We require throughout that
the residual sizes \(t_i\) satisfy \(c_3t\le t_i\le t\), and that
all missing degrees are at most \(C_3 a_0 t\), for appropriate fixed
\(c_3,C_3>0\).

For an unfilled column \(c\), let \(p_i(x,c)\) be the marginal of
edge \(x\) at its colour's cell in a uniform perfect matching of
that residual graph. Use only colours with cells there.
Track the matrix
\[
 A_c=\sum_{i,x} p_i(x,c)L_x
\]
on \(S\setminus Z_c\) and the corresponding weighted incidences
from each \(v\notin G_c\) to \(U_c\) in Lemma~\ref{lem:rank}.
Also track \(A_*\) for one of the extra positions in each colour,
with all colours included, on \(S\). The extra positions within a
colour are interchangeable.

Initially all matrices and scalar quantities have bounded norm,
by the original degree bound and Lemma~\ref{lem:matching}.
For a physical column the initial weights satisfy the assumptions
on \(x\) in Lemma~\ref{lem:rank}. The missing colours are precisely
those occupied by exceptional or extra edges. Early and reserved
edges cost maximum degree \(o(\eta^{20}n)\), and each allowed
remaining edge of an eligible colour has weight
\((1+O(a_0)+o(\eta^{20}))/r\).
Stop at the first violation of the size or missing-degree requirements
or the first deviation of a tracked quantity by more than
\(\varepsilon=n^{-\alpha/40}\) from its initial value.

At a step before stopping, for the current column \(c\), sample
\(s\) edges independently with replacement from \(p_i(\cdot,c)\)
for each colour with a cell there. Use independent samples across
colours. Give each draw weight \(1/s\), adding weights if it is
repeated. The resulting vector \(y\) has sum one in every such
colour and total \(r_c'\). Its expected Laplacian is \(A_c\).
For any sufficiently small fixed \(\zeta>0\),
\[
 \Pr\big(\|L(y)-A_c\|>\zeta\eta\mid\text{past}\big)
 \le O(n)\exp(-\Omega(\eta^2s)).
\]
Indeed, each matrix term has norm at most \(2/s\), and
\(L_x^2=2L_x\) gives variance parameter at most \(2\|A_c\|/s\).
The scalar incidence tests have the same estimate by the scalar
Bernstein inequality, since the means are bounded. As
\(\varepsilon=o(\eta)\), Lemma~\ref{lem:rank} applies on these
events of small error. The support has degree \(O(s)\) by the
diagonal entries of its weighted Laplacian.

\subsection{Keeping the marginals exact}

Call a draw good when all the preceding tests pass. Simply conditioning
on this event can change the edge marginals. We use a small change of
measure to avoid any drift. The argument will also give a bound on the
probability of prescribing several edges in a column.

\begin{lemma}\label{lem:restore}
Let \(X_1,\ldots,X_N\) be pairwise independent finite-valued
random variables on a finite probability space with law \(\mu\).
Suppose every positive atom of each marginal has mass at least
\(\rho>0\). If an event \(B\) has probability \(\delta\le1/6\)
with \(5N\delta\le \rho\), there is a probability law \(\nu\) on
\(B^c\) with the same individual marginals and \(\nu\le2\mu\).
\end{lemma}
\begin{proof}
Discard null outcomes. Let \(Y\) be the vector of all centred
indicators \(\mathbf{1}_{\{X_i=a\}}-\Pr(X_i=a)\). For any linear
functional \(f\), write \(Z=f(Y)=\sum_i Z_i(X_i)\) by grouping
coordinates, so each summand is centred. Pairwise independence gives
\[
 Z_i(a)=\mathbb E[Z\mid X_i=a],
 \qquad \|Z\|_\infty\le (N/\rho)\mathbb E|Z|.
\]
Indeed, conditioning on any one coordinate leaves all other summands
centred, and the absolute conditional mean is at most
\(\mathbb E|Z|/\rho\). Consider the compact convex set of vectors \(\mathbb E[wY]\)
where \(w=0\) on \(B\) and \(3/4\le w\le5/4\) elsewhere.
For the given functional take
\(w=\mathbf{1}_{B^c}(1+\operatorname{sgn}(Z)/4)\). Then
\[
 \mathbb E[wZ]\ge\tfrac14\mathbb E|Z|
      -\tfrac54\delta\|Z\|_\infty\ge0.
\]
Thus no strict separating functional exists and the set contains
zero. Choose a weight giving zero and put
\(d\nu=w\,d\mu/\mathbb Ew\). Since \(\mathbb Ew\ge5/8\),
the density is at most two.
\end{proof}

Apply Lemma~\ref{lem:restore} to the individual draws, counting
repetitions separately. Here \(N\le ns\), \(\rho=1/(2n)\) by Lemma~\ref{lem:matching}, and the
probability of failing the tests is at most \(n^{-40}\). Draw under
the corrected law, then sample a rainbow basis from the convex
decomposition of the empirical weights. Every edge has its original
matching marginal, since each draw has kept its law. Any prescribed
collection of cells can be realised only if every specified edge
appears in its own sample. This event costs at most twice its
probability under independent sampling.
The chosen basis still has maximum degree \(O(s)\).

\subsection{Control along the process}

Fix the column order. Conditional on any history before stopping,
the partner selected in a given colour has its uniform matching
marginal. In a uniform matching, revealing that partner leaves a
uniform matching on the residual graph. The tower property therefore
makes every future matching marginal a martingale until it is frozen.
The same holds for the tracked matrices and scalar tests by linearity.

Every step changes a tracked matrix by \(O(s/t)\) in norm.
Indeed the change on surviving edges is \(O(1/t^2)\) per edge by
Lemma~\ref{lem:matching}. Their unweighted Laplacian sum is bounded
in the positive semidefinite order by \(O(t)\) times the old tracked
matrix, by the lower marginal bound. Each removed edge loses
\(O(1/t)\) in weight and the removed set has degree \(O(s)\).
The scalar incidence bounds follow in the same way. Freeze the tests for the current column at their values just before
its exposure. Update all other active tests through the step causing
a stop, then freeze them as well. The sum of squared bounds on the centred
increments is \(O(s^2/L)\). Matrix Azuma, applied to both signs,
and its scalar counterpart show that a deviation stop has
overwhelmingly small probability, since
\(\varepsilon^2 L/s^2\) is at least a positive power of \(n\).
There are only polynomially many quantities and times to test.

For completeness, the missing-degree condition needs control in
both vertex classes. If the process stops, complete each remaining
matching uniformly for this test alone. Such matchings exist because
each previous assigned edge had positive marginal at the time.
Conditional on any fixed column order, each colour now has exactly
the law of a uniform perfect matching of its initial graph. Indeed,
before and after the stop its next partner, even given the histories
of all colours, has the uniform residual matching marginal.
Induction on the exposed positions gives the assertion. Thus for a
single colour we can use an independent uniform matching and a random
column order.

Each remaining suffix of physical columns is a uniform subset of
the original middle columns. Hypergeometric bounds give \(t_i\ge c_3t\)
for all suffixes with overwhelming probability, using the \(L\)
extra positions when \(m'\le L\). For any edge, its initially
forbidden columns number \(O(a_0n)\), so only \(O(a_0t)\) lie
in a given suffix. Conversely fix a position, including any final
cell for this test, and mark the originally forbidden edges.
Given the whole uniform matching, the physical positions matched
to marked edges form a set of size \(O(a_0n)\) independent of the
order. The same suffix estimate applies. Among the \(L\) extra
positions only \(O(a_0L)\) have marked partners with overwhelming
probability. Expose them successively and use the upper bound
\(O(1/n)\) on each partner throughout these \(o(n)\) exposures.
All the tail estimates hold uniformly since \(a_0L\gg\log n\).

Taking a union bound
shows that with probability \(1-o(1)\) all middle columns are filled
without a stop. Let \(F_i\) be the resulting \(L\) leftover edges
of colour \(i\). At each final cell of colour \(i\) at most
\(O(a_0L)\) of \(F_i\) are forbidden. Moreover
\[
 A_*=\frac1L\sum_i L(F_i)
\]
at the end, since all remaining positions are interchangeable.
Thus the combined leftovers have maximum degree \(O(L)\).

\section{Completing the last columns}\label{sec:last}

\subsection{Placing the leftovers}

Independently for each colour \(i\), mark a uniform \(L\)-subset
of its \(h_i\) final cells. We place \(F_i\) in those cells,
requiring that at a column no two placed edges meet the same
class other than \(G_c\) of the initial contraction.
Call the classes other than \(G_c\) small. They have size at most two.

For a given leftover edge, only \(O(\gamma Q)\) of the original
\(h_i\) cells are forbidden. Thus among the marked cells only
\(O(\gamma L)\) are forbidden with overwhelming probability.
For each marked cell the reverse bound \(O(a_0L)\) on forbidden
edges was already proved. We now bound the additional conflicts
when we place the colours in succession.

Fix one edge of \(F_i\) and condition on the marks of \(i\). At
a marked column only \(O(L)\) other colours have a leftover edge
meeting either of its small endpoint classes. For any \(j\) distinct
columns and a specification of one such rival at each, the probability
that every specified rival has marked the indicated cell is at most
\((CL/Q)^j\). This holds even for a repeated rival, by sampling
without replacement. Thus the probability of losing at least
\(j=\lceil L/8\rceil\) choices for this edge to earlier placements
is at most
\[
 \binom Lj(CL^2/Q)^j=o(n^{-A})
\]
for every fixed \(A\).

In the reverse direction, fix \(i,c\). All \(L\) candidate edges
together touch \(O(L)\) vertices in small endpoint classes, hence
at most \(O(L^2)\) rival colours could interfere. The number of
these marking the column has mean \(O(L^3/Q)=O(1)\) and is
at most \(\log^2 n\) with overwhelming probability. Each rival's
actual edge rules out at most \(4D\) edges of \(F_i\).
Consequently at each successive placement the bipartite graph on
\(F_i\) and the marked cells has minimum degree greater than \(L/2\)
on both sides, so Hall's theorem gives a perfect matching.

At any column \(c\) the \(d_c\) marks number \(O(nL/Q)\)
simultaneously with overwhelming probability by independence
between colours. The placed edges form a matching of small classes
and a star at \(G_c\) with different small leaves, on disjoint
supports. They are independent. After contraction the new small
classes have size at most four and the distinguished class has
absorbed at most \(2d_c\) extra vertices. The remaining rank is
\(r_c''=r_c'-d_c\), equal to the number of unmarked cells.

\subsection{Independence at a fixed column}

For each colour assign its \(q_i\) reserved lists to its \(q_i\)
unmarked final cells by an independent uniform bijection. Only
one edge will be used from each assigned list. We need the original
sampling law of these lists, even though the middle columns
and the placements of \(F_i\) depend on them.

If the earlier stages fail, set all \(F_i\) to the empty set before
generating the marks. Generate the marks regardless of failure and make the list assignments regardless of whether
the marked cells could be filled. At a fixed column \(c\) give
each colour without an unmarked cell there a fresh uniform list
index as well, used only for probability estimates. Conditional on
all the original lists, earlier stages and mark patterns, the
indices for this single column are independent and uniform in
their respective ranges. In particular their conditional law is
constant as a function of the marks. Two consequences will be used.
First, unconditionally, the lists queried at \(c\) are independent
uniform \(R_0\)-subsets of the original internal forests, even
if one fixes the marks in advance. Second, conditional on the lists,
the leftovers and the queried indices, the marks still follow
their original independent row laws. We estimate failure events
on this extended experiment and intersect the resulting good events.
No successful earlier stage is imposed on the unconditional list law.

\subsection{Small flats}

At the fixed column, delete from consideration edges incident with
\(Z_c\) or becoming loops in the final contraction. For the small-flat
test only, ignore also all edges meeting the distinguished class
or \(V(J_c)\). We claim this loses at most \(0.03R_0\) entries
in each queried list with probability \(1-o(1)\), simultaneously.
The fixed supports \(Z_c,V(J_c),G_c\) hit \(o(n)\) edges in each
original forest, so they cost at most \(0.01R_0\) by the unconditional
list law.

For the remaining exclusions fix the queries and the leftovers
before the marks, as justified above. A new loop between small
classes, or an endpoint absorbed into the distinguished class,
requires an actually placed leftover touching one of the original
small endpoint classes. Each entry has at most \(O(L)\) candidate
leftover edges witnessing such a change. Each actual witness accounts
for at most \(4D\) entries of a given list. Distinct actual witnesses
in that column have distinct colours. Thus a loss of \(0.02R_0\)
would give \(j=\lfloor0.02R_0/(4D)\rfloor\) distinct witness colours
for different entries. Enumerating the entries and possible edges,
and requiring their colours to mark \(c\), gives probability at most
\(\binom{R_0}{j}(CL^2/Q)^j\). This estimate also allows the
matching in the marked cells to depend on the queries.

Suppose now that \(b+1\) unmarked lists are confined, after the
required deletions, to a flat of rank \(b\le r_c''/2\).
For \(b=0\) the preceding loss bound already forbids this.
Otherwise retain the nonsingleton blocks in the partition of
contracted classes. These involve at most \(2b\) classes.
Remove the distinguished class and record only the remaining
physical vertices and their partition into blocks. This uses
at most \(8b\) vertices, so there are \(n^{O(b)}\) records.
The forest rank of the recorded internal pairs is at most
\(b+|J_c|+|Y_c|+d_c\le 0.51r\), by lifting the contraction
and then restricting it. For each of the \(b+1\) lists at least
\(0.97R_0\) entries would have to be among these pairs.
Any original internal forest has at most \(0.51r\) such edges
out of at least \(r-\gamma n\). For a fixed record and chosen
colours the unconditional probability is at most
\(\exp(-\Omega(R_0(b+1)))\), by hypergeometric tails and
independence between colours. This pays for all records and
choices of colours, without specifying the enlarged distinguished
class in advance.

\subsection{Large flats}

Let \(b>r_c''/2\) and \(k=r_c''-b\ge1\).
Use all list entries except deleted edges and genuine loops.
In the lifted partition any crossing edge avoiding \(Z_c\)
is legal. Fix the mark patterns with the above size bounds.
For failure there must be at most \(k-1\) unmarked colours with
a crossing edge in their lists. For \(k\le c_2\eta n\), the argument
of Lemma~\ref{lem:cut} leaves \(\Omega(\eta n w)\) edges
among the other colours in their original internal forests, where
\(w\) is again the size off a largest block. In addition to the
\(k-1\) possible hitters, we have discarded \(O(e_*+a_0n+d_c)\)
colours, costing \(o(\eta n w)\) crossing edges. The miss
probability is at most \(\exp(-\Omega(\eta R_0 w))\) for each
partition and hitter set. Their number is \(n^{O(w)}\).

For \(k>c_2\eta n\) each tested colour has at least
\(k-\gamma n-D|Z_c|\ge k/2\) original crossing edges, by lifting
the flat and using the forest rank. There are \(b+1=\Omega(n)\)
tested colours. The probability \(\exp(-\Omega(R_0 k))\) pays for
\(n^{O(n)}\) choices. In both ranges we have counted all physical
partitions with the indicated rank and crossing bounds, including
whichever ones the actual leftover matching might produce. The
bounds hold for every fixed allowable mark pattern, and
\(\eta R_0\gg\log n\).

The estimates for both ranges and all final columns have total
failure probability \(o(1)\). Rado's theorem yields a choice in
each unmarked cell completing the required basis. Each list occurs
in only one such cell. Perform the switches of
Lemma~\ref{lem:reserve} to free exactly the chosen edge. All
other listed edges remain in early columns of their own colour.
Thus all internal edges have been used once.

\section{Putting the parts back together}\label{sec:end}

Fix one output column. Temporarily omit the exceptional children
and their incident exceptional extra edges. In each large part where
there was no star to contract, the internal edges form a tree on
the retained vertices. If a part was active, contract the trees in
all the other large parts. The connecting edges then give exactly
the components obtained by removing the active part from the tree
on parts, each with one attachment to it. The component selected
in Section~\ref{sec:between} connects the centre of the contracted
star to all its leaves by the actual extra edges. This realizes the
connectivity represented by the star. Every other component has
its one attachment. If there was no star, the connecting tree alone
joins the internal trees.

Finally, every omitted exceptional child attaches by its own edge
to a retained vertex. All connecting endpoints and all other edges
used above avoid the omitted children. We have a connected graph
with \(n\) edges on \(n+1\) vertices, hence a tree. Its cells give
one edge per colour, and all placements preserved the original
edge inventory. This proves Theorem~\ref{th:trees}.

\section{Counting solutions and prescribing columns}

\begin{proof}[Proof of Theorem~\ref{th:count}]
Fix everything chosen before the middle stage, including the orders
in which middle columns are processed in the different parts. We
may choose these data so that the conditional probability of success
through the last stage is at least \(1/2\), by averaging over the
experiment just proved successful with probability \(1-o(1)\).
We impose no conditioning on future success when running the
remaining steps. Work through one part at a time.

In each part count only the steps at which at least \(n/\lambda\)
middle columns remain. At such a step with \(l\) unfilled cells, fix
one proposed edge for each of those cells. Before a stop, each
matching marginal is at most \(C\lambda/n\), by the residual size
bounds and Lemma~\ref{lem:matching}. In the product experiment the
probability that every proposed edge appears among the draws of
its own colour is at most \((Cs\lambda/n)^l\). This uses only the
union bound over the \(s\) draws within each cell and independence
across cells. The rounding can select only drawn edges.
Lemma~\ref{lem:restore} therefore bounds the conditional probability of
the proposed column segment by \(2(Cs\lambda/n)^l\).

There are \(O_K(n)\) counted steps. Their cell counts sum to
\(n^2-O_{K,D}(n^2/\lambda)\). Indeed, early and final columns use
at most \(n(T+Q)\) cells and the omitted tail of each part uses
at most \(n\lceil n/\lambda\rceil\). Connecting edges use \(nq\)
cells, exceptional colours at most \(ne_*\), and all extra edges
together at most \(\sum_f\sigma(S_f)\). These bounds hold for
every admissible preliminary choice.

Fix a complete array. Its entries at the counted steps will never
be changed by the final switches, which act only in early columns.
Multiply the conditional bounds along histories agreeing so far,
discarding stopped histories and bounding all other steps by one.
The probability of success with that particular output is at most
\[
 2^{O_K(n)}(Cs\lambda/n)^{n^2-O_{K,D}(n^2/\lambda)}
 =\exp\{-n^2\log n+O_{K,D}(n^2\log\log n)\}.
\]
The claimed lower bound follows by summing over the possible outputs.
\end{proof}

\subsection*{How different must the columns be from the rows?}
One might hope to recover the input paths as the column edge sets.
In fact the following examples force almost every cell to miss its
prescribed set, despite having many rainbow tree decompositions.

\begin{proposition}\label{prop:separate}
For every sufficiently large \(n\) there are \(n\) Hamilton paths
of edge multiplicity at most two for which every row arrangement,
under every permutation of the prescribed column sets, has exactly
\(n^2-2n\) misses for even \(n\) and \((n-1)^2\) for odd \(n\).
Here we compare unordered endpoint pairs, ignoring colour. A miss is
an entry outside the prescribed edge set of its column.
\end{proposition}
\begin{proof}
Use the classical Walecki construction. On \(\{\infty\}\cup\mathbb Z_{2m}\)
the cycles
\[
 \infty,s,s-1,s+1,s-2,s+2,\ldots,s-(m-1),s+(m-1),s-m,\infty
 \qquad(0\le s<m)
\]
partition the edges. Indeed the finite edges of each cycle are exactly
the distinct-endpoint pairs of sums \(2s-1\) and \(2s\) modulo \(2m\),
and the two ends of the finite paths together exhaust the residues.
For \(n=2m\) delete one edge from each cycle and use each path twice.
For \(n=2m-1\) delete the vertex \(\infty\) from every cycle, use
one resulting path once and each other path twice.

Distinct paths are edge-disjoint. If a path has multiplicity \(a\),
precisely the \(a^2\) intersections of its rows and prescribed
columns are correct for that path. This gives \(2n\) correct cells
in the even case and \(2n-1\) in the odd case. Theorem~\ref{th:count}
still applies to both families. Thus an abundance of rainbow tree
decompositions can coexist with almost complete failure of the
prescribed edge sets.
\end{proof}

For paths the remaining question is whether the multiplicity bound
can be removed. The proof uses it twice in a substantial way.
Nearly tight sets have linear size, and deleting the vertices of
a short connecting path costs little at every remaining vertex.
Both conclusions can fail when many paths share a long segment.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}